\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\hypersetup{pdftitle={Calibrated sequential mergers of three Jordan blocks under the Aluthge transform},
 pdfauthor={Robert Barritz},pdfsubject={Preprint; Version 3; 28 October 2026},
 pdfkeywords={Aluthge transform, Jordan blocks, sequential crossover, weak links}}
\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\DeclareMathOperator{\up}{up}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\numberwithin{equation}{section}
\PaperTitle{Calibrated sequential mergers of three Jordan blocks under the Aluthge transform}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{3}
\PaperEditionDate{28 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Three fixed Jordan blocks are joined by two positive links that vanish as
positive powers of a small parameter. We give a candidate joint limit for
ordinary half Aluthge iteration when the two initial crossover exponents are
strictly ordered. The first merger changes the background seen by the remaining
link and accelerates the second merger. For blocks of sizes $p,q,r$, when the
last two merge first, links $a\eps^\alpha,b\eps^\beta$ give late exponent
$4[\alpha+\beta r/(q+r)]/(p+q+r)$ and matrix entrance amplitude
$a b^{r/(q+r)}[2^{p+q+r-2}(p-1)!(q+r-1)!]^{-1/2}$.
Both discrete profile limits are uniform on compact positive crossover
windows in a specified moving triangular gauge. The proof combines a graded
early passage, a uniform estimate through the interval between mergers and an
exact weighted-product identity. The latter calibrates the late entrance
without assuming a normalized matrix variation through the first merger.
\end{abstract}
\PaperAssuranceStatus{Under AIM-R v2.6 Accepted, Theorem~\ref{thm:main} has
candidate status: a complete proposed analytical argument and scoped AI
examinations are supplied, but the established-status verification threshold
has not been met. Block sizes, positive link coefficients and powers are fixed,
and their initial crossover exponents must be strictly unequal.}

\section{Introduction}
For an invertible matrix $T=U|T|$, its ordinary half Aluthge transform is
\[
 \Delta(T)=|T|^{1/2}U|T|^{1/2}=|T|^{1/2}T|T|^{-1/2}.
\]
The iterates of every finite matrix converge to a normal matrix
\cite{APS}. For a unipotent matrix the limit is the identity. A small entry
joining Jordan blocks changes their nilpotent type without changing any
eigenvalue, and qualitative convergence does not specify when the resulting
transition occurs. The calibrated two-block analysis in \cite{Barritz}
addresses this question for a single positive joining link.

With two weak links there is a further question: does the first transition
alter the time and normalization of the second? The answer proposed here is
explicit. When blocks $q,r$ merge before block $p$ joins them, the remaining
growth exponent changes from $(p+q)/4$ to $(p+q+r)/4$. A fractional power of
the first merged link remains in the late entrance amplitude. This cannot be
obtained by substituting a parameter tending to zero into a fixed-link
asymptotic without controlling its constants.

Two difficulties require that control. At the three-block background an
unseeded outer rectangular mode can grow faster than either adjacent mode.
Independent block signs force it to begin at the product of the two weak
parameters, which permits a graded estimate. After the first merger, some
nonleading rectangular modes can still grow. A uniform plateau estimate
suppresses them relative to the new simple top mode over the diverging
waiting interval. An exact nonlinear product identity then determines the
nonzero late coefficient, rather than assuming a first-variation limit.

The background geometry and single-block profiles are classical ingredients
of nilpotent moment-map analysis \cite{SV}. The one-link paper \cite{Barritz}
provides the normalization, full real triangular spectrum and all-later-time
discrete-to-cubic comparison used here. Its written proof basis is retained
with its candidate assurance; reusing it does not upgrade that assurance.
Izumi's continuous approximation \cite[Proposition A.1]{Izumi} instead uses a
shrinking transform parameter on compact physical-time intervals. The present
transform parameter is fixed at one half and the crossover times diverge.
Antezana--Lim \cite{AL} study inverse and twisted-transform iteration; their
fixed-matrix results do not supply the joint calibrated limit considered here.
The accompanying report records the exact source comparisons and their limits.

We restrict attention to the two strict merger orders. At equality the
intervening waiting interval disappears and the simultaneous two-amplitude
problem is different. No result uniform across that boundary is asserted.

\section{The family, references and main result}\label{sec:statement}
Let $J_k=\sum_{i=1}^{k-1}E_{i,i+1}$, with $J_1=0$. Fix integers
$p,q,r\geq1$ and real numbers $a,b,\alpha,\beta>0$, and put $n=p+q+r$.
The initial matrix is $T_0=I+N_0$, where
\begin{equation}\label{eq:initial}
 N_0=J_p\oplus J_q\oplus J_r
       +a\eps^\alpha E_{p,p+1}
       +b\eps^\beta E_{p+q,p+q+1},\qquad \eps>0.
\end{equation}
All parameters other than $\eps$ remain fixed. For an upper unipotent $T_m$,
let $R_m$ be the positive-diagonal upper Cholesky factor satisfying
$R_m^\top R_m=|T_m|$, and define
\begin{equation}\label{eq:gauge}
 T_{m+1}=R_mT_mR_m^{-1},\qquad N_m=T_m-I.
\end{equation}
For every $m$ there is an orthogonal matrix $U_m=U_m(\eps)$ such that
\[
 T_m=U_m\Delta^m(T_0)U_m^\top.
\]
Indeed, the polar factorization $R_m=V_m|T_m|^{1/2}$ gives
$T_{m+1}=V_m\Delta(T_m)V_m^\top$; equivariance proves the formula
inductively with $U_0=I$ and $U_{m+1}=V_mU_m$. The conjugator generally
changes with $m$ and $\eps$. Every matrix-profile assertion below uses
the specified triangular gauge; only unitarily invariant consequences,
such as the Frobenius-energy limit, are asserted for the ordinary iterates.

All matrix norms are Frobenius norms unless an operator norm is specified.
For a real strictly upper triangular $Z$, write
\begin{equation}\label{eq:field}
 C(Z)=Z^\top Z-ZZ^\top,\qquad
 G(Z)=\frac Z2+\frac18[\up(C(Z)),Z],
\end{equation}
where $\up$ takes the strict upper part and half the diagonal. Define
\[
 W_k=2\sum_{i=1}^{k-1}\sqrt{i(k-i)}E_{i,i+1},\qquad
 C_{u,v}=\bigl[2^{u+v-2}(u-1)!(v-1)!\bigr]^{-1/2}.
\]
We use $C(Z)$ for the commutator and $C_{u,v}$ only for this scalar constant.
For positive integers $u,v$ and $c>0$, let $w_{u,v;c}(\sigma)$ be the
positive bidiagonal reference of $Z'=G(Z)$ satisfying
\begin{equation}\label{eq:reference}
 w_{u,v;c}(\sigma)=W_u\oplus W_v+
 c e^{(u+v)\sigma/4}E_{u,u+1}
 +O(e^{(u+v)\sigma/2})\quad(\sigma\to-\infty).
\end{equation}
It is unique in the full real triangular asymptotic class in
\eqref{eq:reference}, exists for every real $\sigma$, and tends to $W_{u+v}$
as $\sigma\to\infty$. These reference facts are included in
Proposition~\ref{prop:baseline}. Define their first-link energies by
$u_i(\sigma)=[w_{u,v;c}(\sigma)]_{i,i+1}^2$ for $1\leq i<u+v$.
They obey
\[
 \frac{du_i}{d\sigma}
 =u_i\left(1+\frac{u_{i-1}-2u_i+u_{i+1}}8\right),
 \qquad u_0=u_{u+v}=0.
\]

\begin{theorem}[Candidate separated-merger law]\label{thm:main}
Put $\gamma_1=(p+q)/4$, $\gamma_2=(q+r)/4$ and $\gamma=n/4$.
Suppose first that
\begin{equation}\label{eq:ordering}
 \kappa_e=\frac{\beta}{\gamma_2}<\frac{\alpha}{\gamma_1},
 \qquad \text{equivalently, }d:=\alpha-\kappa_e\gamma_1>0.
\end{equation}
Set
\[
 \kappa_l=\kappa_e+\frac d\gamma
   =\frac4n\left(\alpha+\frac{r\beta}{q+r}\right),
 \qquad c_l=a b^{r/(q+r)}C_{p,q+r}.
\]
Uniformly for $x$ in any compact subset of $(0,\infty)$,
\begin{align}
 \sqrt{m_e}\,N_{m_e}(\eps)&\longrightarrow
 W_p\oplus w_{q,r;bC_{q,r}}(\log x),
 &m_e&=\lfloor x\eps^{-\kappa_e}\rfloor,\label{eq:early-limit}\\
 \sqrt{m_l}\,N_{m_l}(\eps)&\longrightarrow
 w_{p,q+r;c_l}(\log x),
 &m_l&=\lfloor x\eps^{-\kappa_l}\rfloor.\label{eq:late-limit}
\end{align}
If instead $\alpha/\gamma_1<\beta/\gamma_2$, the early limit is
$w_{p,q;aC_{p,q}}(\log x)\oplus W_r$ at exponent $4\alpha/(p+q)$;
the late limit is $w_{p+q,r;c_l}(\log x)$ with
\[
 \kappa_l=\frac4n\left(\beta+\frac{p\alpha}{p+q}\right),
 \qquad c_l=b a^{p/(p+q)}C_{p+q,r}.
\]
The corresponding Frobenius-energy limits hold for the ordinary iterates.
\end{theorem}

The two time exponents satisfy
$\kappa_e<\kappa_l<\alpha/\gamma_1$ in the first ordering: the second
merger is later than the first and earlier than the remaining original
pair would predict in isolation. The two displayed limits describe compact
windows at separated scales; they assert neither an error rate nor
uniformity as the strict inequality approaches equality.

\section{Analytical background and uniform comparison}\label{sec:background}
The following facts from the one-link analysis are stated with the
hypotheses needed here. They also explain which parts of the new argument
require a separate estimate.

\begin{proposition}[Imported analytical facts]\label{prop:baseline}
At fixed dimension, the full triangular cubic equation
\[
 Y'=\frac18[\up(C(Y)),Y]
\]
exists for all positive times. Positive first links remain positive, and
$E=\norm Y^2$ satisfies $E'=-\norm{C(Y)}^2/8\leq-c_n E^2$ for some $c_n>0$.
For a size-$k$ block with positive first links, its rescaling
$\sqrt{t+1}Y(t)$ tends to $W_k$, at every logarithmic exponential rate
strictly below one. The differential of $G$ at $W_k$ on the real strictly
upper space is self-adjoint with spectrum at most $-1$.

At $W_u\oplus W_v$, each rectangular cross block is an invariant summand
of the differential. Its largest eigenvalue is the simple value
$(u+v)/4$, with unit eigenvector $E_{u,u+1}$, and every other cross
eigenvalue is at most $(u+v)/4-1/2$. The full differential is self-adjoint.
The references \eqref{eq:reference} exist and are unique in their stated
full-space asymptotic class.

For two unit Jordan blocks joined by a link $\delta$, perform the first
$M$ Cholesky--Aluthge steps \eqref{eq:gauge}, with $M\geq0$ fixed,
and then take the rescaled cubic flow. Its first
variation $V$ at $\delta=0$ satisfies
\begin{equation}\label{eq:face-variation}
 e^{-(u+v)\tau/4}V(\tau)\longrightarrow C_{u,v}E_{u,u+1}.
\end{equation}
The coefficient is the same for every fixed prefix. An orthogonal spectator
block leaves this face calculation unchanged. For the reversed prefix
used in Section~\ref{sec:matching}, the corresponding variation is the
cubic reversal of this one, as justified there.

Finally, on any bounded family of real upper unipotent initial matrices
in fixed dimension, there are uniform constants $M_0,C$ such that, for
$M\geq M_0$, the cubic trajectory starting at $Y(0)=N_M$ satisfies
\begin{equation}\label{eq:transfer}
 \norm{N_{M+k}-Y(k)}\leq\frac{C}{\sqrt{M+1}}\norm{Y(k)},\qquad k\geq0,
 \qquad \norm{Y(k)}^2\leq\frac{C}{M+k+1}.
\end{equation}
The comparison is in the same positive-diagonal triangular gauge.
\end{proposition}

\begin{proof}[Proof basis and bounded-family reuse]
The complete proposed derivations are in \cite[Lemmas 3.2, 4.1, 4.2
and 5.1, with Sections 5--6]{Barritz}; their exact source sections are
included in the support. We recall the features relevant to the present
reuse. On the unit sphere of strictly upper triangular matrices,
$\norm{C(Y)}>0$, since a normal nilpotent matrix is zero. Homogeneity gives
$\norm{C(Y)}\geq c\norm Y^2$. The energy identity gives global existence
and uniformly bounds the rescaled trajectories on bounded initial families.
The exact first-link equation is
\begin{equation}\label{eq:first-link}
 \frac{G(Z)_{i,i+1}}{Z_{i,i+1}}
 =\frac12+\frac{C(Z)_{ii}-C(Z)_{i+1,i+1}}{16}
\end{equation}
whenever that link is nonzero; its multiplicative form preserves positivity.
The isolated-block weighted flag identity identifies the unique positive
profile $W_k$. The internal spectral bound then gives every decay rate
below one.

For precision about the cross spectrum, put $A=W_u/2$, $B=W_v/2$ and
$H_k=\diag(k-1,k-3,\ldots,1-k)$. On a real $u$-by-$v$ matrix $X$ define
$DX=A^\top X-XB^\top$ and $QX=-H_uX+XH_v$. The differential is
\[
 L=\frac12I-\frac12D^*D+\frac14Q.
\]
Its orthogonal ladder decomposition has eigenvalues
\[
 \frac12-\frac{\ell(\ell+2)-j^2-4j}{8},\qquad
 \ell=u+v-2,u+v-4,\ldots,|u-v|,\quad
 j=\ell,\ell-2,\ldots,-\ell.
\]
This gives the simple top and gap stated above; restriction to the negative
weight spaces in a single block gives the internal bound $-1$.
Subordinate cross modes can be positive, so their suppression must use
the gap rather than internal stability. The strongest ancient orbit is
the unique fixed point of the variation-of-constants equation on an early
half-line in the class \eqref{eq:reference}. Constructing it in the
invariant bidiagonal space and using full-space uniqueness gives the
reference stated here; the positive energy system supplies its global
continuation.

For \eqref{eq:face-variation}, the bridge derivative times the weighted
product of internal links, with weights $i/u$ on the left and $(v-j)/v$
on the right, is exactly one on the disconnected background. Each finite
discrete conjugator has determinant one on both background blocks, and
the continuous diagonal generator has trace zero on each. These two
telescoping identities cancel the finite prefix before a limit is taken.
The internal limiting product is $1/C_{u,v}$ after its physical-time
power is removed. The cross spectral gap then suppresses every component
other than $E_{u,u+1}$, giving \eqref{eq:face-variation}; the detailed
variation estimate is in \cite[Section 5.1]{Barritz}.

For \eqref{eq:transfer}, the one-step energy decrement is uniformly
coercive on a bounded upper unipotent family. Thus $\norm{N_m}^2\leq
C/(m+1)$ and both $\sum_{m\geq M}\norm{N_m}^3$ and
$\sum_{m\geq M}\norm{N_m}^4$ are uniformly summable. Removing the commuting
upper square root $(I+N)^{1/2}$ from the Cholesky conjugator leaves a
conjugator with polar logarithm $C(N)/16+O(\norm N^3)$, uniformly in a
fixed small norm ball. The comparison uses the left quotient
$X=K\backslash\mathrm{GL}_n(\mathbb C)$, $K=\mathrm U(n)$, with its
canonical Hadamard metric normalized by the Frobenius norm on Hermitian
tangents at $KI$:
\[
 d(Kg,Kh)=\left(\sum_i\log^2\sigma_i(hg^{-1})\right)^{1/2}.
\]
Let $g_k$ be the discrete upper product and $h(t)$ the positive-diagonal
QR upper factor of the continuous horizontal lift. Both conjugate the
same $N_M$, giving $N_{M+k}=g_kN_Mg_k^{-1}$ and
$Y(k)=h(k)N_Mh(k)^{-1}$. Convex gradient-flow contraction bounds
$d(Kg_k,Kh(k))\leq D_M\leq C/\sqrt{M+1}$. Thus the upper
positive-diagonal matrix $Q=h(k)g_k^{-1}$ satisfies
\[
 \norm{Q^*Q-I}_{\rm op}\leq e^{2D_M}-1.
\]
It is itself the upper Cholesky factor of $Q^*Q$. For large fixed $M$,
local Lipschitz continuity of Cholesky at $I$ gives
$\norm{Q-I}_{\rm op}+\norm{Q^{-1}-I}_{\rm op}\leq CD_M$.
The identity $N_{M+k}=Q^{-1}Y(k)Q$ now yields the relative estimate
\eqref{eq:transfer}. Recovery takes place near $I$, without an
entry-dependent re-triangularization of a nearly disconnected nilpotent
matrix. These constants use only dimension and a bound on initial energy; no
inverse weak link, nonzero minor or fixed nilpotent orbit type occurs.
Consequently the proof applies to the bounded two-parameter family here,
including its disconnected boundary. This is the bounded-family reuse of
the written comparison proof, not an appeal to a fixed-link asymptotic.
\end{proof}

For each fixed finite $M$, the family $N_M(\delta_1,\delta_2)$ is real
analytic in independent real parameters near zero. Positive matrix roots
and Cholesky factors are analytic on the positive-definite cone.
With $t$ denoting physical cubic time, set
\begin{equation}\label{eq:rescaled-prefix}
 Z_{M,\eps}(\tau)=\sqrt{t+1}\,Y_{M,\eps}(t),\qquad
 \tau=\log(t+1),\qquad Y_{M,\eps}(0)=N_M(\eps).
\end{equation}
Then $Z'=G(Z)$. Its zero-link background approaches
$P=W_p\oplus W_q\oplus W_r$ exponentially. Along that background each
linear summand has a uniform propagator bound given by its limiting
spectral exponent, multiplied by a fixed constant: the exponentially
decaying coefficient error is integrable. Constants may depend on fixed
$M$, which will remain fixed until the final discrete comparison.

\section{A weighted product across a cut}\label{sec:calibration}

The late entrance is determined by a scalar product that retains the
effect of the earlier weak link. Its evolution depends on the energy of
the entire remaining cross block, so it also controls entries above the
first superdiagonal.

For a cut of sizes $u,v\geq1$, write
$\ell_i=Z_{i,i+1}>0$. Define
\begin{equation}\label{cal:def}
 F_{u,v}(Z)=\ell_u
   \prod_{i=1}^{u-1}\ell_i^{i/u}
   \prod_{j=1}^{v-1}\ell_{u+j}^{(v-j)/v}.
\end{equation}
An empty product is one. The total exponent in this product is $(u+v)/2$.

\begin{lemma}[Exact product drift]\label{cal:product}
Let $Z$ be a real strictly upper triangular solution of $Z'=G(Z)$ with
positive first links, and write
\[
 Z=\begin{pmatrix}A&X\\0&B\end{pmatrix}
\]
at the cut $u\mid v$. Then
\begin{equation}\label{cal:drift}
 \frac{d}{d\tau}\log F_{u,v}(Z)
   =\frac{u+v}{4}-\frac{u+v}{16uv}\norm X_F^2.
\end{equation}
In particular, for any $\tau\geq0$ on the trajectory,
\begin{equation}\label{cal:integrated}
 F_{u,v}(Z(\tau))e^{-(u+v)\tau/4}
 =F_{u,v}(Z(0))
   \exp\!\left(-\frac{u+v}{16uv}\int_0^\tau\norm{X(t)}_F^2\,dt\right).
\end{equation}
\end{lemma}

\begin{proof}
Set $C=Z^\top Z-ZZ^\top$. The first superdiagonal of a commutator
of two upper triangular matrices uses only their diagonal entries and
first links. Since $\up(C)$ has diagonal $C_{ii}/2$,
\[
 \frac{\ell_i'}{\ell_i}
   =\frac12+\frac{C_{ii}-C_{i+1,i+1}}{16}.
\]
Thus positive first links persist. Multiply these identities by the
exponents in \eqref{cal:def}. The constant terms sum to $(u+v)/4$, and the
diagonal differences telescope to
\[
 \frac1u\tr C_{11}-\frac1v\tr C_{22}.
\]
Block multiplication gives
$\tr C_{11}=-\norm X_F^2$ and $\tr C_{22}=\norm X_F^2$.
This proves \eqref{cal:drift}, and integration proves
\eqref{cal:integrated}. No restriction to bidiagonal matrices was used.
The telescoping remains valid for a singleton block because the
corresponding internal product is empty.
\end{proof}

The product is not conserved on a trajectory with a nonzero cross block.
The accumulated drift in \eqref{cal:integrated} must be retained when a
finite crossover window is examined. It disappears from the entrance
coefficient only after the past cutoff is sent to minus infinity.

\begin{lemma}[Relative normalization after a fixed prefix]\label{cal:prefix}
Fix a finite integer $M\geq0$ in the initial three-block family of
Theorem~\ref{thm:main}, and put $s=q+r$. Then
\begin{equation}\label{cal:prefixlimit}
 \frac{F_{p,s}(N_M(\eps))}
 {a b^{r/s}\eps^{\alpha+\beta r/s}}\longrightarrow1
 \qquad(\eps\downarrow0).
\end{equation}
The analogous assertion holds at the other cut. The convergence is a
relative identity limit, rather than an additive approximation to a
vanishing product.
\end{lemma}

\begin{proof}
For a single triangular step, write $T=I+N$,
$P=|T|$, $R^\top R=P$, where $R$ is upper triangular with positive
diagonal, and $T_+=RTR^{-1}$. First links are multiplied by
$R_{ii}/R_{i+1,i+1}$. Telescoping their weights at a cut $u\mid v$ gives
\[
 \frac{F_{u,v}(N_+)}{F_{u,v}(N)}
   =\det(R_{11})^{1/u}\det(R_{22})^{-1/v}.
\]
The upper unipotent matrix $T$ has determinant one, so $\det R=1$.
Moreover, the leading block of $R^\top R$ is $R_{11}^\top R_{11}$.
Consequently
\begin{equation}\label{cal:discretefactor}
 \frac{F_{u,v}(N_+)}{F_{u,v}(N)}
   =\det(P_{11})^{(u+v)/(2uv)}.
\end{equation}
For positive links all ratios are defined. The determinant factor itself
extends continuously to a disconnected cut, where the literal product
ratio may be $0/0$.

Apply \eqref{cal:discretefactor} $M$ times at $p\mid s$. Exactly
\[
 F_{p,s}(N_0)=\delta_1\delta_2^{r/s}
       =a b^{r/s}\eps^{\alpha+\beta r/s}.
\]
Each of the finitely many determinant factors is positive and continuous
in the independent parameters $(\delta_1,\delta_2)$. At $(0,0)$ the
$p$ block is disconnected and unipotent; the leading block of $|T_m|$
is its absolute value and has determinant one. Every factor therefore
tends to one. Their finite product proves \eqref{cal:prefixlimit}.
No estimate is divided by a small first link. The proof at the opposite
cut uses the reversed internal weights in the same telescoping identity.
\end{proof}

The internal factor in \eqref{cal:def} at $W_u\oplus W_v$ equals
\begin{equation}\label{cal:internalfactor}
 R_{u,v}=2^{(u+v-2)/2}\sqrt{(u-1)!(v-1)!}=C_{u,v}^{-1}.
\end{equation}
Indeed the first-link sequence $w_i(k)=2\sqrt{i(k-i)}$ is symmetric,
so
\[
 \prod_{i=1}^{k-1}w_i(k)^{i/k}
 =\prod_{i=1}^{k-1}w_i(k)^{(k-i)/k}
 =\left(2^{k-1}(k-1)!\right)^{1/2}.
\]
Thus a limiting normalized product determines the matrix entrance
coefficient by multiplication by $C_{u,v}$.

\section{The first merger and the remaining cut}\label{sec:early}

Fix a finite burn-in $M$, before taking $\eps\to0$, and let
$Z_\eps(\tau)$ be the rescaled full cubic solution starting at
$N_M(\delta_1,\delta_2)$. In this section
\[
 \delta_1=a\eps^\alpha,\qquad \delta_2=b\eps^\beta,\qquad
 \gamma_1=\frac{p+q}{4},\quad \gamma_2=\frac{q+r}{4},\quad
 \gamma_{13}=\frac{p+r}{4}.
\]
We assume that the $q,r$ pair merges first. Thus
\begin{equation}\label{early:times}
 \kappa_{\rm e}=\frac{\beta}{\gamma_2},\qquad
 d=\alpha-\kappa_{\rm e}\gamma_1>0,\qquad
 T_{\rm e}=\kappa_{\rm e}\log(1/\eps),\qquad h=\eps^d.
\end{equation}
The purpose of the following quantitative statement is to retain control
of the still-small link through the first merger. Mere convergence to a
one-link profile would not give the estimate needed for the second merger.

\begin{lemma}[Early passage with a small remaining cut]\label{early:main}
For every fixed $M$, uniformly on compact real $\theta$ intervals,
\begin{equation}\label{early:limit}
 Z_\eps(T_{\rm e}+\theta)
   \longrightarrow W_p\oplus w_{q,r;bC_{q,r}}(\theta).
\end{equation}
Let $X_\eps$ denote the entire $p$-by-$(q+r)$ upper-right block of
$Z_\eps$, including its entries in the old $p$-by-$r$ block. For every
fixed real $S$, there are constants $C_S,\eps_S>0$ such that
\begin{equation}\label{early:cut}
 \sup_{0\leq\tau\leq T_{\rm e}+S}\norm{X_\eps(\tau)}
       \leq C_S h,
 \qquad
 \int_0^{T_{\rm e}+S}\norm{X_\eps(\tau)}^2\,d\tau
       \leq C_S h^2
 \quad(0<\eps<\eps_S).
\end{equation}
Constants may depend on the fixed data, $M$ and $S$. No uniformity as
$d\downarrow0$, $S\to\infty$ or $M\to\infty$ is asserted here.
\end{lemma}

\begin{proof}
We first keep $\delta_1,\delta_2$ independent near zero. Finite triangular
Aluthge updates are real analytic there, because positive matrix roots and
positive-diagonal Cholesky factors are analytic on the positive-definite
cone. Both the update and $G$ commute with independent orthogonal block
signs. The three internal blocks are consequently even in each parameter;
the $12,23,13$ blocks have characters odd/even, even/odd and odd/odd,
respectively. This uses analyticity in two variables, without requiring
the fractional-power $\eps$ curve to be twice differentiable at zero.

Write $Z_0$ for the disconnected background, $D$ for the block-diagonal
part of $Z-Z_0$, and $X_1,X_2,X_{13}$ for its $12,23,13$ blocks. Put
$\zeta=\norm D$, $x_j=\norm{X_j}$ and $x_{13}=\norm{X_{13}}$.
For one $c_0\geq1$, the initial estimates are
\begin{align}\label{early:initial}
 \zeta(0)&\leq c_0(\delta_1^2+\delta_2^2),&
 x_j(0)&\leq c_0|\delta_j|,&
 x_{13}(0)&\leq c_0|\delta_1\delta_2|,\\
 \norm{X_j(0)-\delta_j V_j(0)}
   &\leq c_0|\delta_j|(\delta_1^2+\delta_2^2),\qquad j=1,2,\nonumber
\end{align}
where $V_j$ is the corresponding first variation at $(0,0)$.

\paragraph{Polynomial orders and linear bounds.}
The linearized equations along $Z_0$ preserve the internal and the three
cross-block summands. After removing these linear terms, their remainders
satisfy, on one fixed small tube,
\begin{align}\label{early:remainders}
 \norm{R_D}&\leq C(\zeta^2+x_1^2+x_2^2+x_{13}^2),\\
 \norm{R_1}&\leq C[(\zeta+x_1^2+x_2^2+x_{13}^2)x_1+x_2x_{13}],\nonumber\\
 \norm{R_2}&\leq C[(\zeta+x_1^2+x_2^2+x_{13}^2)x_2+x_1x_{13}],\nonumber\\
 \norm{R_{13}}&\leq C[(\zeta+x_1^2+x_2^2+x_{13}^2)x_{13}+x_1x_2].\nonumber
\end{align}
Here and below $C\geq1$ is fixed before shrinking the tube. These
inequalities retain all matrix entries. To verify the allowed orders,
$G$ is linear plus cubic and has the stated sign characters. For example,
the nonlinear $12$ types are $DX_1$, $X_2X_{13}$, $D^2X_1$,
$DX_2X_{13}$, $X_1^3$, $X_1X_2^2$ and $X_1X_{13}^2$. The other two
lists follow by permuting the characters. Internal types are $D^2,D^3$,
$X_j^2,DX_j^2$ and $X_1X_2X_{13}$. On a tube of radius at most one,
these have the bounds in \eqref{early:remainders}. Noncommutative order
only changes finite coefficient bounds. Since the background orbit has
compact closure, one $C$ works for every $\tau\geq0$.

Proposition~\ref{prop:baseline} gives exponential convergence of $Z_0$ to
$P=W_p\oplus W_q\oplus W_r$. Its limiting differential has internal
spectrum at most $-1$ and cross top exponents $\gamma_1,\gamma_2,
\gamma_{13}$. Fix $\sigma_0=1/2$. The variational propagators therefore
satisfy, with $K_b\geq1$ independent of $\tau\geq v\geq0$,
\begin{equation}\label{early:propagators}
 \norm{U_D(\tau,v)}\leq K_be^{-\sigma_0(\tau-v)},\qquad
 \norm{U_j(\tau,v)}\leq K_be^{\gamma_j(\tau-v)}.
\end{equation}
Indeed, the coefficient error from the self-adjoint limiting operator is
exponentially decaying and integrable; variation of constants and
Gronwall multiply the limiting semigroup bound by a finite factor.
The essential mixed gap is
\begin{equation}\label{early:mixed-gap}
 g_{13}=\gamma_1+\gamma_2-\gamma_{13}=q/2>0.
\end{equation}

\paragraph{A closed graded bootstrap.}
Set $A=\delta_1e^{\gamma_1\tau}$ and
$B=\delta_2e^{\gamma_2\tau}$. Choose, in this order,
\[
 L_b=2K_bc_0+1,\quad
 H_b=2K_bc_0+2K_bCL_b^2/\sigma_0+1,\quad
 J_b=2K_bc_0+2K_bCL_b^2/g_{13}+1,\quad S_b=H_b+L_b^2+1.
\]
Let $\rho_0\leq1$ be a tube radius for \eqref{early:remainders}.
Choose $\eta>0$ so small that
\begin{gather}\label{early:eta}
 J_b^2\eta^2\leq1,\qquad
 2L_b\eta+2H_b\eta^2+J_b\eta^2<\rho_0,\\
 \frac{K_bC}{\sigma_0}(2H_b^2+J_b^2)\eta^2\leq H_b/4,\qquad
 \frac{2K_bCS_bJ_b}{g_{13}}\eta^2\leq J_b/4,\nonumber\\
 K_bC(S_b+J_b)\eta^2\left(\frac1{2\gamma_1}+
                    \frac1{2\gamma_2}\right)\leq1/4.\nonumber
\end{gather}
We claim that, while $\max(A,B)\leq\eta$,
\begin{equation}\label{early:graded}
 x_1\leq L_bA,\qquad x_2\leq L_bB,\qquad
 \zeta\leq H_b(A^2+B^2),\qquad x_{13}\leq J_bAB.
\end{equation}
Under these provisional bounds,
\begin{align*}
 \zeta+x_1^2+x_2^2+x_{13}^2&\leq S_b(A^2+B^2),\\
 \norm{R_D}&\leq C[L_b^2+(2H_b^2+J_b^2)\eta^2](A^2+B^2),\\
 \norm{R_{13}}&\leq C[L_b^2+2S_bJ_b\eta^2]AB,\\
 \norm{R_j}&\leq CL_b(S_b+J_b)(A\text{ or }B)(A^2+B^2).
\end{align*}
The stable convolution in \eqref{early:propagators} bounds an $A^2$
forcing by $A(\tau)^2/\sigma_0$, and similarly for $B^2$. The outer
convolution bounds $AB$ by $A(\tau)B(\tau)/g_{13}$. The adjacent
convolutions have denominators $2\gamma_1$ and $2\gamma_2$; for example,
\[
 \int_0^\tau e^{\gamma_1(\tau-v)}A(v)B(v)^2\,dv
 \leq\frac{A(\tau)B(\tau)^2}{2\gamma_2}.
\]
Using \eqref{early:initial} and \eqref{early:eta}, explicitly,
\begin{align*}
 \frac{\zeta}{A^2+B^2}
 &\leq K_bc_0+\frac{K_bC}{\sigma_0}
       [L_b^2+(2H_b^2+J_b^2)\eta^2]<3H_b/4,\\
 \frac{x_{13}}{AB}
 &\leq K_bc_0+\frac{K_bC}{g_{13}}[L_b^2+2S_bJ_b\eta^2]<3J_b/4,\\
 \frac{x_j}{A\text{ or }B}&\leq K_bc_0+L_b/4<3L_b/4.
\end{align*}
All initial
bounds have strict slack and the proposed trajectory remains inside
$\rho_0$. A first-exit argument proves \eqref{early:graded} up to the
stated endpoint, with constants independent of the interval length.
Subtracting the linear first variation in the adjacent equations gives
\begin{equation}\label{early:variation}
 \norm{X_2-\delta_2V_2}\leq C_2B(A^2+B^2),
\end{equation}
and the analogous bound for $X_1$. One may take
$C_2=K_bc_0+K_bCL_b(S_b+J_b)\max\{(2\gamma_1)^{-1},
(2\gamma_2)^{-1}\}$.

\paragraph{Identification of the early orbit.}
On the face $\delta_1=0$, the first block is an orthogonal spectator.
The calibrated one-link first variation from
Proposition~\ref{prop:baseline} therefore gives
\begin{equation}\label{early:calibrated-variation}
 e^{-\gamma_2\tau}V_2(\tau)
      \longrightarrow C_{q,r}E_{p+q,p+q+1}.
\end{equation}
This constant is independent of fixed $M$: the discrete derivative of
the joining link times the weighted internal-link product is exactly one
at each finite prefix, and the identical physical-time continuous product
remains one. The isolated block limits identify its value as $C_{q,r}$.

For fixed $\theta$, $A(T_{\rm e}+\theta)=ah e^{\gamma_1\theta}$
and $B(T_{\rm e}+\theta)=be^{\gamma_2\theta}$. The rescaled cubic
family is globally bounded: nilpotent coercivity gives
\[
 \frac{d}{d\tau}\norm Z^2
  =\norm Z^2-\frac18\norm{Z^\top Z-ZZ^\top}^2
  \leq\norm Z^2-c\norm Z^4.
\]
Compactness and the polynomial equation yield ancient subsequential
limits of $Z_\eps(T_{\rm e}+\theta)$. For sufficiently negative fixed
$\theta$, \eqref{early:graded}--\eqref{early:calibrated-variation} show
that every such limit has zero $12$ and $13$ blocks and expansion
\[
 P+bC_{q,r}e^{\gamma_2\theta}E_{p+q,p+q+1}
       +O(e^{2\gamma_2\theta}).
\]
The direct-sum subspace $X=[X_{12}\ X_{13}]=0$ is preserved by $G$;
ODE uniqueness therefore keeps these two blocks zero for every $\theta$.
The $p$-block decouples; write it as $W_p+D_p(\theta)$. Its internal
differential is self-adjoint with spectrum at most $-1$, so for sufficiently
ancient times $\mathcal E_p=\norm{D_p}^2$ satisfies
$\mathcal E_p'\leq-\mathcal E_p$. For $\theta_-<\theta$ in that interval,
\[
 \mathcal E_p(\theta)\leq e^{-(\theta-\theta_-)}\mathcal E_p(\theta_-).
\]
The ancient expansion gives
$\mathcal E_p(\theta_-)=O(e^{4\gamma_2\theta_-})$; sending
$\theta_-\to-\infty$ forces $D_p=0$. ODE uniqueness extends this
identity to every finite time; for $p=1$ the internal perturbation space
is empty. The remaining $q\mid r$ block now satisfies exactly the
two-block ancient class in Proposition~\ref{prop:baseline}, which
identifies the limit with $W_p\oplus w_{q,r;bC_{q,r}}$.
No strongest-mode uniqueness at the full three-block core is used:
its outer exponent can be larger.
Every subsequence has the same limit. Finite-time continuous dependence
extends it from ancient intervals to each fixed compact interval,
proving \eqref{early:limit}.

\paragraph{The full remaining cut.}
Choose fixed $\theta_0$ with $be^{\gamma_2\theta_0}=\eta/2$.
Before $T_{\rm e}+\theta_0$, \eqref{early:graded} gives
\[
 \norm{X_\eps}^2=x_1^2+x_{13}^2
       \leq(L_b^2+J_b^2\eta^2)A^2.
\]
Since $A(T_{\rm e}+\theta_0)=ah e^{\gamma_1\theta_0}$, its
supremum is $O(h)$ and its integrated square is $O(h^2)$, using
$\int_0^T A^2\leq A(T)^2/(2\gamma_1)$. On the common global norm
ball, invariance of the cut $X=0$ gives $\norm{G_X}\leq L_*\norm X$.
Gronwall over the fixed interval from $T_{\rm e}+\theta_0$ to
$T_{\rm e}+S$ preserves both estimates for any fixed $S>\theta_0$.
For $S\leq\theta_0$ they already follow from the tube. This proves
\eqref{early:cut}, with every old $13$ entry included.
\end{proof}

\section{Uniform passage from the merged core}\label{sec:plateau}

After the first merger the relevant equilibrium is $Q=W_p\oplus W_s$,
where $s=q+r$ and $\gamma=(p+s)/4$. We prove a local passage statement
whose constants do not depend on the duration of the intervening interval.
It allows arbitrary small cross-block data; its positive normalization
will come from the cut product, rather than a prescribed matrix variation.

\begin{lemma}[Uniform plateau estimate]\label{plateau:tube}
There are $\rho,\delta_0>0$, depending only on $p,s$, such that for every
$H_0\geq1$ one can choose $\eta,B_0,K_D,K_1,K_2>0$ as follows. Write
$Z_h=Q+D_h+X_h$, with $D_h$ block diagonal and $X_h$ the entire
$p$-by-$s$ cross block, and suppose
\[
 \norm{D_h(0)}\leq\delta_0,\qquad \norm{X_h(0)}\leq H_0h,
 \qquad 0<h\leq\eta.
\]
No regularity in the parameter $h$ is required. Set $\nu=3/4$, $g=1/2$,
and let $P_-$ be the orthogonal projection in the cross space onto the
complement of $e=E_{p,p+1}$. For
$0\leq t\leq\gamma^{-1}\log(\eta/h)$,
\begin{align}\label{plateau:bounds}
 \norm{X_h(t)}&\leq B_0h e^{\gamma t},\\
 \norm{D_h(t)}&\leq\delta_* e^{-\nu t}+K_Dh^2e^{2\gamma t},
       \qquad\delta_*=\norm{D_h(0)},\nonumber\\
 \norm{P_-X_h(t)}&\leq K_1h e^{(\gamma-g)t}
                         +K_2h^3e^{3\gamma t}.\nonumber
\end{align}
In particular, with $t_h=\gamma^{-1}\log(1/h)$, for each fixed
$\sigma\leq\gamma^{-1}\log\eta$ and all sufficiently small $h$,
\begin{equation}\label{plateau:integral}
 \int_0^{t_h+\sigma}\norm{X_h(t)}^2\,dt
       \leq\frac{B_0^2}{2\gamma}e^{2\gamma\sigma}.
\end{equation}
The radii $\rho,\delta_0$ can be chosen independently of $H_0$; the
remaining constants and the smallness threshold may depend on $H_0$.
\end{lemma}

\begin{proof}
The cut-sign involution $\diag(I_p,-I_s)$ fixes $D$ and changes $X$ to
$-X$. Taylor expansion of the equivariant cubic field at $Q$ gives
\[
 D'=L_DD+R_D(D,X),\qquad X'=L_XX+R_X(D,X),
\]
where, on the unit product ball, one fixed $C\geq1$ satisfies
\begin{equation}\label{plateau:remainders}
 \norm{R_D}\leq C(\norm D^2+\norm X^2),\qquad
 \norm{R_X}\leq C(\norm D+\norm X^2)\norm X.
\end{equation}
The internal remainder is even in $X$, and the cross remainder is odd;
the term $D^2X$ is absorbed by $\norm D\norm X$ on this ball.
Proposition~\ref{prop:baseline} gives self-adjoint $L_D,L_X$, internal
spectrum at most $-1$, and simple cross top $\gamma$ with every other
cross eigenvalue at most $\gamma-g$. Empty internal or complementary
spaces have zero projections and cause no exception.

Choose $\rho\leq1$ so that $C\rho\leq1/4$, and take any
$0<\delta_0\leq\rho/4$. These choices precede $H_0$. Absorbing
$C\norm D^2\leq C\rho\norm D$ in variation of constants yields,
while in the tube,
\begin{align}\label{plateau:volterra}
 \norm{D(t)}&\leq\delta_* e^{-\nu t}
        +C\int_0^t e^{-\nu(t-v)}\norm{X(v)}^2\,dv,\\
 \norm{X(t)}&\leq H_0h e^{\gamma t}
    \exp\!\left(C\int_0^t(\norm{D(v)}+\norm{X(v)}^2)\,dv\right).
       \nonumber
\end{align}
These scalar Volterra inequalities also hold at zeros of the norms and
do not divide by a small matrix entry.

Define
\[
 B_0=2H_0e^{C\delta_0/\nu},\qquad
 K_D=\frac{CB_0^2}{\nu+2\gamma},
\]
and choose $\eta>0$ so small that
\begin{equation}\label{plateau:eta}
 B_0\eta\leq\rho/2,\qquad
 \delta_0+K_D\eta^2\leq\rho/2,\qquad
 \frac{C(1+C/\nu)B_0^2\eta^2}{2\gamma}\leq\log(3/2).
\end{equation}
Under the provisional bound $\norm{X(t)}\leq B_0h e^{\gamma t}$,
the first equation in \eqref{plateau:volterra} gives the internal bound
in \eqref{plateau:bounds}, and integration gives
\[
 \int_0^t\norm{D(v)}\,dv
 \leq\delta_0/\nu+(C/\nu)\int_0^t\norm{X(v)}^2\,dv.
\]
For $h e^{\gamma t}\leq\eta$, the last integral is at most
$B_0^2\eta^2/(2\gamma)$. The second equation in
\eqref{plateau:volterra} and \eqref{plateau:eta} improve the cross bound
to $(3/4)B_0h e^{\gamma t}$, and both coordinates remain at most $\rho/2$.
Their strict slack rules out a first exit. Local continuation proves the
first two bounds throughout the claimed interval, and integration of
the cross bound proves \eqref{plateau:integral}.

For the complement, \eqref{plateau:remainders} now gives
\[
 \norm{R_X(t)}\leq CB_0\delta_0h e^{(\gamma-\nu)t}
                 +C(B_0K_D+B_0^3)h^3e^{3\gamma t}.
\]
Since $P_-$ commutes with the self-adjoint $L_X$, variation of constants
on that subspace yields the last estimate in \eqref{plateau:bounds},
with, for example,
\[
 K_1=H_0+\frac{CB_0\delta_0}{\nu-g},\qquad
 K_2=\frac{C(B_0K_D+B_0^3)}{2\gamma+g}.
\]
The choice $\nu=3/4>g=1/2$ makes the transient denominator positive.
Subordinate cross modes may themselves grow; the argument uses their
strict gap below $\gamma$, not their stability.
\end{proof}

\begin{corollary}[Product-calibrated passage]\label{plateau:product}
In Lemma~\ref{plateau:tube}, suppose all first links are positive and,
for the cut product $F_{p,s}$ of Lemma~\ref{cal:product},
\begin{equation}\label{plateau:product-hypothesis}
 F_{p,s}(Z_h(0))/h\longrightarrow f,\qquad 0<f<\infty.
\end{equation}
Then
\begin{equation}\label{plateau:convergence}
 Z_h(t_h+\sigma)\longrightarrow w_{p,s;fC_{p,s}}(\sigma)
\end{equation}
uniformly on every compact real $\sigma$ interval. The conclusion needs
no differentiable initial family and no normalized matrix first variation.
\end{corollary}

\begin{proof}
The tube estimates and the polynomial equation give compactness on each
fixed sufficiently ancient $\sigma$ interval after translation by $t_h$.
In a subsequential limit $Z_*=Q+D_*+X_*$, they imply
\begin{equation}\label{plateau:ancient-bounds}
 D_*=O(e^{2\gamma\sigma}),\qquad X_*=O(e^{\gamma\sigma}),
 \qquad P_-X_*=O(e^{3\gamma\sigma}).
\end{equation}
The homogeneous terms in the internal and complementary estimates vanish
on translation, with factors $h^{\nu/\gamma}$ and $h^{g/\gamma}$.
Writing $z=\langle X_*,e\rangle$ in the top line gives
$z'=\gamma z+O(e^{3\gamma\sigma})$. Hence
$(e^{-\gamma\sigma}z)'=O(e^{2\gamma\sigma})$ is integrable at
minus infinity, and for some real $c$,
\begin{equation}\label{plateau:ancient-expansion}
 Z_*(\sigma)=Q+ce^{\gamma\sigma}e+O(e^{2\gamma\sigma}).
\end{equation}
The tube alone would allow $c=0$. For instance, in dimension two a
positive initial bridge of size $h^2$ is $O(h)$ but disappears at this
time shift. The scalar normalization in
\eqref{plateau:product-hypothesis} excludes that possibility.

The exact product identity of Lemma~\ref{cal:product}, with
$k=(p+s)/(16ps)$, gives
\begin{equation}\label{plateau:product-flow}
 F_{p,s}(Z_h(t_h+\sigma))e^{-\gamma\sigma}
  =\frac{F_{p,s}(Z_h(0))}{h}
     \exp\!\left(-k\int_0^{t_h+\sigma}\norm{X_h(v)}^2\,dv\right).
\end{equation}
Along the chosen subsequence its integral converges to
$\int_{-\infty}^\sigma\norm{X_*(v)}^2\,dv$. To see this with the
correct order, split at $t_h+\tau_-$ for fixed $\tau_-<\sigma$. Compact
convergence handles $[\tau_-,\sigma]$, whereas \eqref{plateau:integral}
bounds the preceding integral by $B_0^2e^{2\gamma\tau_-}/(2\gamma)$.
The limiting integral has the same tail bound by
\eqref{plateau:ancient-bounds}. Take $h\to0$ first, then $\tau_-\to-\infty$.
In particular the finite late-window nonlinear drift has not been set to zero.

Taking the limit in \eqref{plateau:product-flow}, and only afterward
$\sigma\to-\infty$, yields
\[
 \lim_{\sigma\to-\infty}F_{p,s}(Z_*(\sigma))e^{-\gamma\sigma}=f.
\]
By \eqref{cal:internalfactor}, the internal weighted product at $Q$ equals
\[
 2^{(p+s-2)/2}\sqrt{(p-1)!(s-1)!}=C_{p,s}^{-1}.
\]
Together with \eqref{plateau:ancient-expansion}, this identifies
$c=fC_{p,s}>0$. Strongest-ancient uniqueness in
Proposition~\ref{prop:baseline} identifies every subsequential limit
with the same positive bidiagonal reference. Only its uniqueness argument
is used; no initial-family smoothness hypothesis is imported. This gives
full convergence on ancient compact intervals. Fixing one such time and
using finite-time continuous dependence along the globally defined reference
extends convergence to every compact real interval, proving
\eqref{plateau:convergence}.
\end{proof}

\section{Matching the two mergers}\label{sec:matching}

We prove the first ordering of Theorem~\ref{thm:main}; the other ordering
is justified at the end of the section. Put $s=q+r$ and
\[
 \gamma_1=\frac{p+q}{4},\quad \gamma_2=\frac{s}{4},\quad
 \gamma=\frac n4,\qquad
 \kappa_e=\frac{\beta}{\gamma_2},\quad
 d=\alpha-\kappa_e\gamma_1>0.
\]
For fixed finite $M$, let $Y_{M,\eps}$ be the cubic flow starting at the
\emph{full} matrix $N_M(\eps)$, and set
\[
 Z_\eps(\tau)=e^{\tau/2}Y_{M,\eps}(e^\tau-1),\quad
 T_e=\kappa_e\log(1/\eps),\quad h=\eps^d.
\]
All constants in the continuous passage below may depend on this fixed
$M$. The uniform comparison in Proposition~\ref{prop:baseline} is used
only after these continuous limits have been obtained.

\subsection{A fixed restart after the first merger}

The early-passage result, Lemma~\ref{early:main}, gives on each fixed
translated window
\begin{equation}\label{match:earlylimit}
 Z_\eps(T_e+v)\longrightarrow
 W_p\oplus w_{q,r;bC_{q,r}}(v).
\end{equation}
For every fixed $S$, it also gives, for the entire $p$-by-$s$ cut $X_\eps$,
\begin{equation}\label{match:entrybounds}
 \norm{X_\eps(T_e+S)}_F\leq H_S h,
 \qquad
 \int_0^{T_e+S}\norm{X_\eps(\tau)}_F^2\,d\tau=O_S(h^2).
\end{equation}
In particular the old $13$ block has not been removed from the data.

Let $Q=W_p\oplus W_s$. In Lemma~\ref{plateau:tube}, choose the
internal neighborhood size $\delta_0$ independently of the initial cross
bound $H_0$. The reference on the right of \eqref{match:earlylimit}
converges to $Q$ as $S\to\infty$. We may therefore choose a sufficiently
large \emph{fixed} $S$ for which its internal displacement is at most
$\delta_0/2$. For small $\eps$, the actual displacement at $T_e+S$ is
at most $\delta_0$. Now take $H_0\geq\max(1,H_S)$ and the resulting
smallness threshold from the plateau lemma. This order of choices is
essential: the tolerance used to choose $S$ does not shrink with an
uncontrolled constant $H_S$.

We next obtain the positive product normalization required by
Corollary~\ref{plateau:product}. By Lemma~\ref{cal:prefix} and
\eqref{cal:integrated},
\[
 \frac{F_{p,s}(Z_\eps(T_e+S))}{h}
 =\frac{F_{p,s}(N_M)}{h}
    e^{\gamma(T_e+S)}
    \exp\!\left(-\frac{n}{16ps}
       \int_0^{T_e+S}\norm{X_\eps(\tau)}_F^2\,d\tau\right).
\]
The exponent identity
\[
 \alpha+\frac{\beta r}{s}-\kappa_e\gamma=d
\]
and \eqref{match:entrybounds} show that
\begin{equation}\label{match:positiveproduct}
 \frac{F_{p,s}(Z_\eps(T_e+S))}{h}
   \longrightarrow f_S=a b^{r/s}e^{\gamma S}>0.
\end{equation}
This is stronger than the upper bound $X_\eps=O(h)$. An arbitrary
positive bridge of size $o(h)$ could satisfy that upper bound and have
zero late entrance; the exact product excludes this possibility for
the present family.

\subsection{The late reference and its coefficient}

Write
\[
 t_h=\gamma^{-1}\log(1/h),\qquad
 T_l=T_e+t_h=\kappa_l\log(1/\eps),\qquad
 \kappa_l=\frac4n\left(\alpha+\frac{r}{q+r}\beta\right).
\]
Apply the plateau lemma to the solution starting at $T_e+S$. Its local
translated coordinate $\sigma$ corresponds to the global late coordinate
$v=\sigma+S$. The product-calibrated corollary and
\eqref{match:positiveproduct} give the local entrance coefficient
$f_SC_{p,s}$. Since $\sigma=v-S$,
\[
 f_SC_{p,s}e^{\gamma(v-S)}
   =a b^{r/s}C_{p,s}e^{\gamma v}.
\]
The arbitrary fixed restart time cancels exactly. Therefore, uniformly
on compact real $v$ intervals,
\begin{equation}\label{match:latelimit}
 Z_\eps(T_l+v)\longrightarrow
 w_{p,s;c_l}(v),\qquad c_l=a b^{r/s}C_{p,s}.
\end{equation}

For clarity, the limit extraction retains the nonlinear product drift.
The early contribution in \eqref{match:entrybounds} tends to zero, and
the plateau estimate gives, for sufficiently negative fixed $v$,
\begin{equation}\label{match:orderedtail}
 \limsup_{\eps\downarrow0}
   \int_0^{T_l+v}\norm{X_\eps(\tau)}_F^2\,d\tau
   \leq C_S e^{2\gamma v}.
\end{equation}
At a fixed $v$ the integral need not tend to zero. Splitting it at a
fixed ancient coordinate $\tau_-<v$, taking $\eps\to0$ on $[\tau_-,v]$, and then
sending $\tau_-\to-\infty$ yields for any late subsequential limit $w$
\[
 F_{p,s}(w(v))e^{-\gamma v}
 =a b^{r/s}\exp\!\left(-\frac{n}{16ps}
       \int_{-\infty}^{v}\norm{X_w(u)}_F^2\,du\right).
\]
Together with \eqref{cal:internalfactor}, this identifies the same
positive coefficient $c_l$. The plateau bounds place $w$ in the full
strongest-ancient class
\[
 w(v)=Q+c_l e^{\gamma v}E_{p,p+1}+O(e^{2\gamma v}).
\]
Only the ancient uniqueness part of Proposition~\ref{prop:baseline}
is used; no differentiability of the family in $h$ is required.
Full-space uniqueness makes the limit the positive bidiagonal reference.
Every subsequence is the same, and finite-time continuous dependence
from one ancient time extends convergence to any compact $v$ interval.
This extension is over a fixed interval, rather than the diverging
waiting time between the mergers.

\subsection{The discrete limit and the order of limits}

For either $\kappa=\kappa_e$ or $\kappa_l$, let
$m=\lfloor x\eps^{-\kappa}\rfloor$ and $k=m-M$. On every compact
$K\subset(0,\infty)$, with $M$ fixed,
\[
 \frac{\sqrt m}{\sqrt{k+1}}\longrightarrow1,\qquad
 \log(k+1)-\kappa\log(1/\eps)\longrightarrow\log x
\]
uniformly for $x\in K$. The uniform comparison of
Proposition~\ref{prop:baseline} gives
\begin{equation}\label{match:comparison}
 \norm{N_{M+k}-Y_{M,\eps}(k)}_F
 \leq\frac{C}{\sqrt{M+1}}\norm{Y_{M,\eps}(k)}_F.
\end{equation}
Its constants cover the bounded two-parameter initial family: the
energy estimate, nilpotent coercivity, analytic factor expansion,
convex-flow contraction and near-identity Cholesky recovery use neither
an inverse weak link nor a nonzero minor. Thus no orbit-type uniformity
is being inferred from a fixed-link convergence theorem.

The cubic energy bound in that proposition also gives
$\norm{Y_{M,\eps}(k)}_F^2\leq C/(M+k+1)$, so
$\sqrt m\norm{Y_{M,\eps}(k)}_F$ is uniformly bounded. Combining
\eqref{match:earlylimit} or \eqref{match:latelimit} with
\eqref{match:comparison} shows that the limsup of the scaled discrete
error on $K$ is at most $C_K(M+1)^{-1/2}$. The continuous limit is
independent of fixed $M$: the early face constant has exact prefix
cancellation, and the late coefficient uses \eqref{cal:prefixlimit}.
Sending $M\to\infty$ \emph{after} $\eps\to0$ proves the first ordering
assertions of Theorem~\ref{thm:main}. No $M(\eps)$ is selected.

\subsection{The opposite ordering}

Let $J$ reverse coordinate order and set $\mathcal R(Z)=JZ^\top J$.
It preserves the real strictly upper triangular space and reverses the
first-link sequence. Since it reverses multiplication order,
\[
 C(\mathcal R Z)=-\mathcal R(C(Z)),\qquad
 \mathcal R(\up(C))=\up(\mathcal R C)\quad(C=C^\top).
\]
The signs from the commutator and $C$ cancel, proving
$G(\mathcal R Z)=\mathcal R(G(Z))$. Reversing $(p,q,r)$ to $(r,q,p)$
and exchanging the links therefore gives the cubic argument for the
opposite strict ordering. The symmetry of each $W_j$ and of $C_{u,v}$
reverses the reference to the required left-merged partition.

No reversal symmetry of the discrete Cholesky update is assumed.
Indeed, write its actual finite prefix as
$N_M=g_MN_0g_M^{-1}$ with $g_M$ upper triangular, positive diagonal and
analytic in the two weak parameters. Then
\[
 \mathcal R(N_M)=\mathcal R(g_M)^{-1}\mathcal R(N_0)\mathcal R(g_M).
\]
Cubic equivariance carries the calibrated face variation of the flow
from the actual $N_M$ to that from $\mathcal R(N_M)$, with the same
constant $C_{u,v}=C_{v,u}$. Thus \eqref{eq:face-variation} is applied to
the genuine prefix before reversal; no assertion for arbitrary triangular
conjugations is needed.
At the fully disconnected background, every diagonal block of $g_M$
has determinant one, as does the corresponding block of
$\mathcal R(g_M)^{-1}$. The same weighted first-link telescoping
therefore fixes the reversed early face constant. Reversal also
exchanges the cut's left and right weight lists, so its late product
has the relative prefix normalization already proved at the opposite
cut. The concrete reversed family has the same two-parameter analyticity,
block-sign characters and initial bounds \eqref{early:initial}. Reversal
also transports its disconnected background, exponential propagator
bounds, positive first links and uniform cubic norm bounds. Together with
the face variation and relative cut normalization just checked, these
are precisely the continuous inputs used above. They are obtained by
transporting the actual prefix flow; no discrete reversal identity is
required. Applying the uniform comparison to the original iterates yields the
second ordering exponent and entrance coefficient
\[
 \kappa_l=\frac4n\left(\beta+\frac{p}{p+q}\alpha\right),
 \qquad c_l=b a^{p/(p+q)}C_{p+q,r}.
\]
This completes the proof of Theorem~\ref{thm:main}.

\section{A worked example and the separated scales}\label{sec:example}
Take $(p,q,r)=(1,1,2)$ and both weak links equal to $\eps$. The first-link
amplitudes of $N_0$ are $(\eps,\eps,1)$. The isolated pair exponents are
$2$ and $4/3$, so the last two blocks merge first. The theorem gives
\[
 \kappa_e=\frac43,\qquad d=\frac13,\qquad
 \gamma=1,\qquad \kappa_l=\frac53,\qquad C_{1,3}^2=\frac18.
\]
The first limiting profile has a zero first link and a two-link $1|2$
reference in its lower block. It goes from squared-link energies $(0,0,4)$
to $(0,8,8)$. At the later scale, write
$U_i(x)=[w_{1,3;C_{1,3}}(\log x)]_{i,i+1}^2$ for the $1|3$ reference
energies in the crossover coordinate $x=e^\sigma$. Then
$U_1(x)\sim x^2/8$, and the internal energies tend to $(8,8)$ as $x\to0$.
Its other endpoint is the $W_4$ profile $(12,16,12)$.
These are analytical endpoint values, not finite numerical extrapolations.

The squared Frobenius energies of the three backgrounds are consequently
$4$, $16$ and $40$. The plateau seen from either adjacent reference is
the same $W_1\oplus W_3$ matrix. With coefficients $a,b$ restored, the
late entrance is $a b^{2/3}/\sqrt8$. Its dependence on $b$ records the
first merger even though the late limiting reference has only one joining
coordinate. The initially remaining $1|1$ pair would have suggested
exponent $2$; its changed size-$3$ neighbor gives exponent $5/3$ instead.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\subsection*{Scope and further directions}
The result fixes three block sizes, unit internal links, two positive real
coefficients and powers, and the ordinary half transform. The matrix law is
in the moving triangular gauge \eqref{eq:gauge}. Equal crossover exponents,
shrinking separation gaps, complex phases, additional outer perturbations,
variable dimensions, more blocks and quantitative convergence rates require
separate analysis. The balanced simultaneous problem is a distinct open
boundary case here; no theorem about it follows by setting $d=0$.

\subsection*{Research standard, status and verification}
Preparation follows AIM-R v2.6 Accepted \cite{AIMR}. The principal result
has candidate status. Its complete proposed analytical argument has undergone
scoped participating AI examination; the established-status verification
threshold has not been met. The trust base includes real matrix square roots
and Cholesky factors, the full triangular spectral calculation, strongest
ancient uniqueness and intrinsic convex-flow comparison from \cite{Barritz}.
Their hypotheses and reuse are explicit in Proposition~\ref{prop:baseline}.
No finite diagnostic is a premise of the joint-limit proof, and no
formalization is claimed. The support maps the actual examinations and their
limits to the proof components.

\subsection*{AI assistance and actual human assessment}
Robert Barritz directed the scope and commissioned preparation and checks,
and retains responsibility for release decisions and corrections. OpenAI
Codex assisted the mathematical development, checking and exposition;
separate GPT contexts provided scoped proof and readability assessments,
whose actual coverage is recorded in the report. Claude (Anthropic) provided
adversarial AI review of Draft 1 and a further PDF-only review of Draft 2;
the report records their distinct scopes and limits.
No human mathematical
examination of this new manuscript is claimed. Reviews of the earlier
one-link paper are not represented as reviews of the present theorem.

\subsection*{Tools and computational resources}
The argument is analytical. Python's standard library was used for exact
finite parity-character classification and artifact checks; earlier floating
diagnostics informed feasibility but do not prove the theorem. LaTeX and PDF
tools served typesetting and inspection. Reading the proof and repeating the
finite support checks require no solver, accelerator or external AI service.
The report distinguishes carried evidence from newly executed checks.

\subsection*{Reproducibility and supporting material}
The companion is {\small\path{ALUTHGE_SEPARATED_MERGERS_SUPPORT_VERSION_3.zip}}.
Begin with its \path{README.md} and
\path{Verification_and_Reproducibility_Report_VERSION_3.md}. It contains the
editable source, exact claim/dependency map, scoped audit evidence and
standard-library checks, including the unchanged source proof basis from
\cite{Barritz}. Inspecting the mathematical proof, repeating the finite
classification and checking exact file identity are separate routes.
The latter two do not certify the universal theorem.

\subsection*{Reuse and declarations}
Original article text and original supporting material are offered under
CC0 1.0. Third-party material retains its rights and attribution.

\subsection*{Corrections}
Reports should identify the edition and affected statement and may use
\url{https://tally.so/r/XxVr7O}. Robert Barritz retains correction
responsibility. Released editions will be preserved and substantive
corrections linked to the affected version under AIM-R's correction process.

\end{document}